\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Simple extensions of polytopes with binary coordinates},
 pdfauthor={Mack Grenfell},
 pdfsubject={Spanning trees, matroid bases, stable sets and 2-level polytopes},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\newtheoremstyle{plainer}{8pt}{8pt}{}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{plainer}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\dto}[1]{\href{https://doi.org/#1}{doi:#1}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\newcommand{\sxc}{\operatorname{sxc}}
\newcommand{\sdim}{\operatorname{sdim}}
\newcommand{\vertx}{\operatorname{vert}}
\newcommand{\diff}{\mathrm d}
\newcommand{\cC}{\mathcal C}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\SP}{\operatorname{ST}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Simple extensions of polytopes\\with binary coordinates\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
An extension of a polytope $P$ is a polytope that projects onto $P$. It
is simple if each of its vertices lies on exactly as many facets as its
dimension. We show that every simple extension of the spanning tree
polytope of $K_n$, $n\ge3$, has at least $n^{n-2}$ facets. The simplex
with one vertex for each tree attains this bound. Kaibel and Walter had
proved the lower bound $\Omega(2^{n-o(n)})$. More generally, suppose that
the affine functions taking only the values $0$ and $1$ on the vertices of
$P$ separate the points of $P$ and that their linear parts form a connected
matroid. Then every simple extension of $P$ maps affinely onto the simplex
on the vertices of $P$. This gives the exact minimum number of facets of a
simple extension for the base polytopes of matroids, the stable set and
matching polytopes of graphs, the path polytopes of acyclic networks, and
the travelling salesman and cut polytopes of complete graphs. Every simple
extension of a $2$-level polytope factors through a product of simplices.
As an application, a centrally symmetric $2$-level polytope is the section
of a simplicial polytope by the whole $(-1)$-eigenspace of a linear
symmetry only if it is a free sum of cubes.\par\endgroup

\section{Introduction}

An \emph{extension} of a polytope $P$ is a polytope $R$ with an affine
surjection $\pi:R\to P$. It is \emph{simple} if every vertex of $R$ lies on
exactly $\dim R$ facets of $R$. Following Kaibel and Walter \cite{KW} we
write $\sxc(P)$ for the smallest number of facets of a simple extension of
$P$. We write $\sdim(P)$ for the smallest dimension of a simple extension.
The two minima are taken separately.

For a finite nonempty set $V$ let $\Delta(V)$ be the simplex of probability
vectors on $V$, with vertices $e_v$ for $v\in V$. Every polytope $P$ with
vertex set $V$ has the simple extension
\[
      \Delta(V)\to P,\qquad \lambda\longmapsto\sum_{v\in V}\lambda_v v .
\]
We call it the \emph{vertex simplex} of $P$. It shows that
$\sxc(P)\le|V|$ and $\sdim(P)\le|V|-1$.

\begin{theorem}\label{t:trees}
Let $\SP(K_n)$ be the convex hull of the edge incidence vectors of the
spanning trees of $K_n$, where $n\ge3$. Then
\[
       \sxc(\SP(K_n))=n^{n-2},\qquad
       \sdim(\SP(K_n))=n^{n-2}-1 .
\]
A simple extension attaining either minimum is affinely isomorphic over
$\SP(K_n)$ to the vertex simplex.
\end{theorem}

Kaibel and Walter introduced $\sxc$ and proved the lower bound
$\Omega(2^{n-o(n)})$ for this polytope \cite[Theorem~5.2]{KW}. Without the
condition of simplicity there are extensions with $O(n^3)$ facets
\cite{Ma}. A recent preprint shows that this is optimal up to a
polylogarithmic factor \cite{PP}.

The proof uses two facts about trees. Their incidence vectors have
coordinates $0$ and $1$, and $\sum_e x_e=n-1$ is, up to scaling, the only
affine equation that they all satisfy. The facets of $\SP(K_n)$ play no
role. In general let $P$ be a polytope of positive dimension. Call an affine
function on $\aff P$ \emph{binary} if on the vertices of $P$ it takes both
values $0$ and $1$ and no others. If enough binary functions exist and
their linear parts are linked by linear relations, then
$\sxc(P)$ is the number of vertices of $P$ (Theorem~\ref{t:binary}).
Table~\ref{tab} lists the cases worked out below, with the earlier results that
we know of.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Polytope & $\sxc$ & Earlier results on $\sxc$\\
\midrule
spanning trees of $K_n$ & $n^{n-2}$ & $\Omega(2^{n-o(n)})$ \cite{KW}\\
bases of a connected matroid & number of bases & uniform \cite{KW}\\
stable sets, connected graph & number of stable sets & \\
matchings, connected graph & number of matchings
    & lower bounds \cite{KW,W}\\
perfect matchings, connected graph$^{*}$ & number of them
    & $K_{2n}$ \cite{KW}, $K_{n,n}$ \cite{W}\\
$s$--$t$ paths, acyclic network$^{**}$ & number of paths & same \cite{KW}\\
tours of $K_n$, $n\ge4$ & $(n-1)!/2$ & \\
cuts of $K_n$, $n\ge3$ & $2^{n-1}$ & \\
\bottomrule
\end{tabular}
\caption{Values of $\sxc$ for polytopes of positive dimension. In all rows
$\sdim$ is one less. The proofs are in Theorem~\ref{t:trees} and
Corollaries~\ref{c:matroid}--\ref{c:paths}, which also treat the disconnected
cases.\quad {}$^{*}$Every edge lies in a perfect matching.\quad
{}$^{**}$No node other than $s,t$ lies on every path.}\label{tab}
\end{table}

The method of Kaibel and Walter records which vertices of $P$ lie below a
facet of $R$. We use the coefficients of slack representations instead.
Each binary function and its complement $1$ minus the function are
nonnegative combinations of the facet slacks of $R$. At a simple vertex of
$R$ above a vertex of $P$, one of the two combinations has only terms that
vanish there, and the linear parts of these terms are independent. This
forces identities between the coefficients that hold over all of $P$
(Lemma~\ref{l:weights}).

Some condition such as the existence of binary functions is needed. The
regular $2^k$-gon has a simple extension with at most $2k$ facets
\cite[Theorem~2.3]{KW}. Our results also do not give $\sxc$ for every
polytope with vertices in $\{0,1\}^d$. For the convex hull of all vertices of the
$3$-cube but one, the binary functions are not connected, and the polytope is not a
product.

If $P$ itself is simple we may take $R=P$. Theorem~\ref{t:two} then says
that a simple $2$-level polytope is a product of simplices. This also follows from
the theorem of Kaibel and Wolff \cite{KWo} that every simple polytope with vertices
in $\{0,1\}^d$ is a product of simplices.

\section{Binary functions}

For an affine function $s$ on an affine space write $\diff s$ for its linear
part. Let $(s_i)_{i\in I}$ be a finite family of nonconstant affine functions.
A \emph{relation} is a vector $(c_i)_{i\in I}$ with
$\sum_i c_i\,\diff s_i=0$. A \emph{minimal dependence} is a nonempty set
$D\subset I$ that is minimal among the supports of nonzero relations. The
relations supported in a minimal dependence $D$ form a line, and the nonzero
ones have no zero entries on $D$. Any relation is a sum of
relations supported on minimal dependences. The \emph{components} of the
family are the classes of the equivalence relation on $I$ generated by lying
in a common minimal dependence. An index in no minimal dependence forms a
component by itself. The family is \emph{connected} if it has exactly one
component. These are the circuits and components of the vector matroid of the
$\diff s_i$.

Let $\pi:R\to P$ be an extension. The fiber $\pi^{-1}(v)$ over a vertex $v$
of $P$ is a nonempty face of $R$, so it contains vertices of $R$. We say that
$\pi$ is \emph{simple over $v$} if one of them lies on exactly $\dim R$ facets
of $R$, and that $\pi$ is \emph{simple over a spanning set} if the
vertices $v$ of $P$ with this property affinely span $\aff P$. A simple
extension is simple over every vertex.

\begin{theorem}\label{t:binary}
Let $P$ be a polytope of positive dimension with vertex set $V$. Suppose
that $P$ has a finite connected family of binary functions that separates the
points of $\aff P$. Let $\pi:R\to P$ be an extension that is simple over a
spanning set. Then there is an affine map $h$ from $R$ onto $\Delta(V)$ such
that $h(x)=e_v$ whenever $\pi(x)=v\in V$. In particular $R$ has dimension at
least $|V|-1$ and at least $|V|$ facets.

Hence $\sxc(P)=|V|$ and $\sdim(P)=|V|-1$. A simple extension attaining
either minimum is affinely isomorphic over $P$ to the vertex simplex.
\end{theorem}

A family of affine functions separates the points of $\aff P$ if and only if
the linear parts span the dual of the translation space of $\aff P$.

All facets below are facets of $R$ inside $\aff R$. For each facet, indexed
by $j$, fix an affine function $g_j$ on $\aff R$ that vanishes on
the facet and is positive on the rest of $R$. Thus
$R=\{x\in\aff R: g_j(x)\ge0\text{ for all }j\}$.

\begin{lemma}\label{l:weights}
Let $(s_i)_{i\in I}$ be a finite family of binary functions on $P$, and let
$\pi:R\to P$ be an extension. There are numbers $A_{ij},B_{ij}\ge0$ with
\begin{equation}\label{e:slack}
      s_i\circ\pi=\sum_j A_{ij}g_j,\qquad
      1-s_i\circ\pi=\sum_j B_{ij}g_j \qquad(i\in I).
\end{equation}
Suppose that $\pi$ is simple over a spanning set. Then for every
component $C$ and every $j$ the number $A_{ij}+B_{ij}$ is the same for all
$i\in C$. Call it $t_{Cj}$, and write $s_C=(s_i)_{i\in C}:\aff P\to\R^C$. Then
\begin{enumerate}
\item[(a)] $\sum_j t_{Cj}g_j=1$ on $R$;
\item[(b)] if $t_{Cj}>0$, then $q_{Cj}=(A_{ij}/t_{Cj})_{i\in C}$ lies in
$[0,1]^C\cap s_C(\aff P)$;
\item[(c)] $s_C\circ\pi=\sum_{j:\,t_{Cj}>0}t_{Cj}\,g_j\,q_{Cj}$ on $R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $f$ be one of the functions on the left of \eqref{e:slack}. It is
nonnegative on $R$ and takes the value zero, so it is zero at some vertex $w$
of $R$. Let $J$ be the set of facets containing $w$. If a vector $u$
satisfies $\diff g_j(u)\ge0$ for all $j\in J$, then $w+\varepsilon u\in R$ for
small $\varepsilon>0$, so $\diff f(u)\ge0$. By Farkas' lemma $\diff f$ is a
nonnegative combination of the $\diff g_j$ with $j\in J$. The same
combination of the $g_j$ equals $f$, since both vanish at $w$. This proves
\eqref{e:slack}.

Write $T_{ij}=A_{ij}+B_{ij}$. Let $v$ be a vertex of $P$ over which $\pi$ is
simple, and let $w$ be a vertex of $R$ above $v$ that lies on exactly
$\dim R$ facets. Let $J$ be the set of these facets. The linear parts
$\diff g_j$ with $j\in J$ span the dual of the translation space of
$\aff R$, because $w$ is a vertex. There are $\dim R$ of them, so they are
linearly independent.

Take any relation $\sum_i c_i\,\diff s_i=0$. If $s_i(v)=0$, then the
first sum in \eqref{e:slack} vanishes at $w$, so $A_{ij}=0$ for
$j\notin J$, and $\diff(s_i\circ\pi)=\sum_{j\in J}A_{ij}\diff g_j$. If
$s_i(v)=1$, then likewise $B_{ij}=0$ for $j\notin J$, and
$\diff(s_i\circ\pi)=-\sum_{j\in J}B_{ij}\diff g_j$. In both cases
\[
  \diff(s_i\circ\pi)=\sum_{j\in J}\bigl(A_{ij}-s_i(v)T_{ij}\bigr)\diff g_j,
  \qquad A_{ij}-s_i(v)T_{ij}=0\ \text{ for }j\notin J .
\]
Multiply by $c_i$ and add. The left sides add up to zero, and the $\diff g_j$
with $j\in J$ are independent. So for every facet $j$ of $R$
\begin{equation}\label{e:key}
                   \sum_i c_i\bigl(A_{ij}-s_i(v)T_{ij}\bigr)=0 .
\end{equation}
For fixed $j$ the left side is an affine function of $v\in\aff P$. It vanishes
on a set that affinely spans $\aff P$. Hence \eqref{e:key} holds for all
$v\in\aff P$. Its linear part gives
\[
                          \sum_i c_iT_{ij}\,\diff s_i=0 .
\]
So $(c_iT_{ij})_i$ is again a relation. If the support of $c$ is a minimal
dependence $D$, this new relation is a multiple of $c$, and therefore $T_{ij}$
is the same for all $i\in D$. This proves that $T_{ij}$ is constant on
components.

Adding the two equations in \eqref{e:slack} gives (a). If $t_{Cj}=0$ then
$A_{ij}=0$ for $i\in C$. So the first equation in \eqref{e:slack} gives (c).
Let $t_{Cj}>0$. Then $q_{Cj}\in[0,1]^C$ because $0\le A_{ij}\le t_{Cj}$. Fix
$v\in\aff P$. By \eqref{e:key} for the relations supported in $C$, the vector
$q_{Cj}-s_C(v)$ is orthogonal to every relation among the
$\diff s_i$, $i\in C$. The orthogonal complement of these relations is the
image of the linear part of $s_C$. Hence $q_{Cj}\in s_C(\aff P)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:binary}]
Let $(s_i)_{i\in I}$ be the family. There is one component, so we drop $C$ from
the notation of Lemma~\ref{l:weights} and write $t_j$, $q_j$ and
$s=(s_i)_{i\in I}$. The map $s$ is injective on $\aff P$ and maps $V$ into
$\{0,1\}^I$.

Let $\pi(x)=v\in V$. By (a) and (c) the point $s(v)$ is the convex combination
of the points $q_j$ with weights $t_jg_j(x)$. All $q_j$ lie in the cube
$[0,1]^I$, and $s(v)$ is a vertex of the cube. So $q_j=s(v)$ whenever
$t_jg_j(x)>0$. Define a map $j\mapsto v(j)$ from the facets with $t_j>0$ to
$V$ as follows. If $q_j=s(u)$ for some $u\in V$, let $v(j)=u$. This $u$ is
unique. For all other $j$ choose $v(j)$ arbitrarily. Put
\[
              h(x)=\sum_{j:\,t_j>0}t_jg_j(x)\,e_{v(j)}\qquad(x\in R).
\]
By (a) this is an affine map from $R$ to $\Delta(V)$. If $\pi(x)=v\in V$, all
terms with nonzero coefficient have $q_j=s(v)$, so $h(x)=e_v$. The image of
$h$ is convex and contains all vertices of $\Delta(V)$. So $h$ is onto.

It follows that $\dim R\ge|V|-1$, and a polytope has at least one more facet
than its dimension. The vertex simplex attains both bounds. Now let $R$ be a
simple extension that attains one of the minima. If $R$ has $|V|$ facets, then
$\dim R\le|V|-1$. So $\dim R=|V|-1$ in either case, and the surjection $h$
is an affine isomorphism. The fiber of $\pi$ over $v\in V$ is not empty and is
mapped to $e_v$. So $\pi(h^{-1}(e_v))=v$. Thus $\pi\circ h^{-1}$ agrees with
the vertex simplex map on the vertices of $\Delta(V)$, and hence everywhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:trees}]
The coordinate functions $x_e$ separate points. Each is binary, since
for $n\ge3$ some spanning trees contain $e$ and others do not. Let
$(c_e)$ be a relation among their linear parts. This means that $\sum_e c_ex_e$ is
constant on spanning trees. Let $ab$ and $ac$ be two edges with a common node.
Take the path with edges $ab,bc$ and the path with edges $ac,bc$, and join all
other nodes to $a$. The two spanning trees differ only in that one contains
$ab$ and the other $ac$. So $c_{ab}=c_{ac}$. The line graph of $K_n$ is
connected, so all $c_e$ are equal. Conversely
$\sum_ex_e=n-1$ on all trees. Thus the relations form a line spanned by the
all-ones vector, the set of all edges is a minimal dependence, and the
family is connected. Every incidence vector is a vertex of the cube and
hence of $\SP(K_n)$. By Cayley's formula there are $n^{n-2}$ of them. Apply
Theorem~\ref{t:binary}.
\end{proof}

Theorem~\ref{t:binary} says more. Let $R$ be any extension of $\SP(K_n)$
with fewer than $n^{n-2}$ facets, simple or not. Then the trees over which it
is simple all lie in a proper affine subspace of $\aff\SP(K_n)$.

\begin{remark}\label{r:unbounded}
Kaibel and Walter define extensions by polytopes, as we do. The lower bounds
remain true if $R$ may be an unbounded polyhedron. Suppose first that $R$ has a vertex.
Then a nonnegative affine function on $R$ that takes the value zero is zero
at some vertex, and the fiber over a vertex of $P$ is a face of $R$ and
contains a vertex. So Lemma~\ref{l:weights} and the construction
of $h$ apply without change. The bound on the number of facets then follows from the
proof of Lemma~\ref{l:product}(b) below instead of from the dimension. If $R$ contains
lines, then $\pi$ is constant along them because $P$ is bounded, and we may
divide by the lineality space.
\end{remark}

\section{Products and examples}

\begin{lemma}\label{l:product}
Let $P=\prod_{C\in\cC}P_C$ be a finite product in which each $P_C$ satisfies
the hypotheses of Theorem~\ref{t:binary}. Let $V_C=\vertx P_C$ and
$n_C=|V_C|$.
\begin{enumerate}
\item[(a)] Let $\pi:R\to P$ be an extension that is simple over a spanning
set. There is an affine map $h$ from $R$ onto $\prod_C\Delta(V_C)$ with
$h(x)=(e_{v_C})_C$ whenever $\pi(x)=(v_C)_C$ is a vertex of $P$.
\item[(b)] A polytope that maps affinely onto $\prod_C\Delta(V_C)$ has at least
$\sum_Cn_C$ facets.
\item[(c)] We have
\begin{equation}\label{e:product}
          \sxc(P)=\sum_{C}n_C,\qquad \sdim(P)=\sum_{C}(n_C-1).
\end{equation}
A simple extension of dimension $\sdim(P)$ is affinely isomorphic over $P$
to the product of the vertex simplices of the $P_C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\pi_C$ be the composition of $\pi$ with the projection to $P_C$. If
$\pi$ is simple over $v$, then $\pi_C$ is simple over $v_C$. So $\pi_C$ is
simple over a spanning set, and Theorem~\ref{t:binary} gives a map
$h_C:R\to\Delta(V_C)$. Let $h=(h_C)_C$. It has the stated values, and its
image is convex and contains all vertices of the product.

(b) This follows from \cite{TWZ}, where the smallest number of facets of an
extension is shown to be additive for a product with a pyramid. Here is a
direct proof. The facet slacks of the product are the coordinates
$\lambda_{C,a}$ with $a\in V_C$. Order $\cC$, and colour each $V_C$ with two
colours, both used. For each pair $(C,a)$ choose a vertex $p_{C,a}$
of the product whose entry at $C$ is $a$, whose entries at later places have
the same colour as $a$, and whose entries at earlier places have the other
colour. We claim that for two different pairs $(C,a)$ and $(D,b)$
\[
      \lambda_{C,a}(p_{D,b})=0\quad\text{or}\quad\lambda_{D,b}(p_{C,a})=0 .
\]
This is clear if $C=D$. Let $C<D$. If both values are nonzero, then the entry of
$p_{C,a}$ at $D$ is $b$, so $a$ and $b$ have the same colour, and the
entry of $p_{D,b}$ at $C$ is $a$, so they have different colours.
This is impossible.

Let $R$ map onto the product, and write each $\lambda_{C,a}$, pulled back to
$R$, as a nonnegative combination of facet slacks of $R$ as in
\eqref{e:slack}. Choose a point $x_{C,a}\in R$ above $p_{C,a}$. Since
$\lambda_{C,a}(p_{C,a})=1$, some facet $j$ has a positive coefficient in the
combination for $\lambda_{C,a}$ and satisfies $g_j(x_{C,a})>0$. Assign it to
$(C,a)$. If the same facet were assigned to $(C,a)$ and to $(D,b)$, both
values in the claim would be positive. So different pairs get different facets.

(c) The product of the vertex simplices is a simple extension with
$\sum_Cn_C$ facets and dimension $\sum_C(n_C-1)$. The bounds follow from (a) and
(b). For the last statement argue as in the proof of
Theorem~\ref{t:binary}.
\end{proof}

A simple extension with the smallest number of facets need not be unique for a
product. The square and the tetrahedron are both simple extensions of the
square with four facets.

\begin{corollary}[Matroids]\label{c:matroid}
Let $M$ be a matroid with at least two bases. For its base polytope
\eqref{e:product} holds, where $C$ runs over the components of $M$ with at
least two elements and $n_C$ is the number of bases of the component $C$.
\end{corollary}

\begin{proof}
The bases of $M$ are the unions of bases of the components. So the base
polytope is the product of the base polytopes of the components, and a
component with one element contributes a point. Let $C$ be a component
with at least two elements. Every element of $C$ lies in a circuit with at
least two elements, so every coordinate is binary. Let $(c_e)$ be a relation
among the $\diff x_e$, $e\in C$. For distinct $e,f\in C$ there is a circuit $K$
containing both. Extend $K\setminus\{e\}$ to a basis $B$ of the component. The only
circuit in $B\cup\{e\}$ is $K$, so $(B\setminus\{f\})\cup\{e\}$ is
also a basis. Comparing the two bases gives $c_e=c_f$. So the relations form a
line spanned by the all-ones vector, and the coordinates form a connected
family. Apply Lemma~\ref{l:product}.
\end{proof}

For uniform matroids this is the theorem of Kaibel and Walter on
hypersimplices \cite[Theorem~4.1]{KW}. For the spanning trees of a connected
graph that is not a tree the components are the blocks. So $\sxc$ is the sum, over the
blocks with at least two edges, of their numbers of spanning trees.

\begin{corollary}[Graphs]\label{c:graph}
\begin{enumerate}
\item[(a)] For the stable set polytope of a graph with at least one node
\eqref{e:product} holds, where $C$ runs over the connected components and
$n_C$ is the number of stable sets of the component, including the empty set.
\item[(b)] For the matching polytope of a graph with at least one edge
\eqref{e:product} holds, where $C$ runs over the connected components
with at least one edge and $n_C$ is the number of matchings in $C$, including
the empty matching.
\item[(c)] Let $G$ be a connected graph with at least two edges, each of which
lies in a perfect matching. For the perfect matching polytope of $G$, $\sxc$
is the number of perfect matchings.
\item[(d)] For the travelling salesman polytope of $K_n$, $n\ge4$, $\sxc$ is
$(n-1)!/2$.
\item[(e)] For the cut polytope of $K_n$, $n\ge3$, $\sxc$ is $2^{n-1}$.
\end{enumerate}
In \textup{(c)}, \textup{(d)} and \textup{(e)} the value of $\sdim$ is one less
than $\sxc$.
\end{corollary}

\begin{proof}
(a) The stable set polytope is the product of those of the components. Let the
graph be connected. The empty set and the single nodes show that the
polytope has full dimension, so the coordinates $x_i$ are independent. For an
edge $ij$ the function $x_i+x_j$ is binary. It forms a minimal dependence with
$x_i$ and $x_j$. The family of all $x_i$ and all $x_i+x_j$ with $ij$ an edge
is therefore connected. This includes the case of a single node. Every vector of a
stable set is a vertex.

(b) Matchings are the stable sets of the line graph.

(c) No edge $uv$ lies in all perfect matchings. Otherwise no other edge at
$u$ or $v$ would lie in a perfect matching, and $G$ would have only one edge. So
all edge coordinates are binary. On perfect matchings the coordinates of the
edges at a node $u$ add up to one, and for each edge at $u$ there is a perfect
matching that contains it and no other edge at $u$. So a linear
combination of these coordinates that is constant on perfect matchings has
equal coefficients, and the edges at $u$ form a minimal dependence. These sets
connect all edges since $G$ is connected. Apply Theorem~\ref{t:binary}.

(d) At each node the edge coordinates add up to two, and any two
edges at the node lie in a common Hamiltonian cycle. A linear combination of
these $n-1\ge3$ coordinates that is constant on Hamiltonian cycles has the same
sum of coefficients on every pair, so all its coefficients are equal. Hence the
edges at a node form a minimal dependence, and these sets connect all edges.
There are $(n-1)!/2$ Hamiltonian cycles.

(e) A cut contains no or two edges of any triangle $ijk$. So
$s_{ijk}=\frac12(x_{ij}+x_{ik}+x_{jk})$ is binary. The three coordinates of a
triangle have independent linear parts, since cuts give the values
$(0,0,0),(1,1,0),(1,0,1),(0,1,1)$. So the three coordinates and $s_{ijk}$ form a minimal
dependence. The triangles connect all edges. The number of cuts is
$2^{n-1}$.
\end{proof}

For complete graphs, (c) is \cite[Theorem~7.1]{KW}, and for complete bipartite
graphs it is \cite[Theorem~3.7.1]{W}. In both cases (b) gives the exact value
where the number of perfect matchings was known to be a lower bound
\cite[Corollary~7.2]{KW}, \cite[Corollary~3.7.2]{W}. A small instance of (a) is
the star with $m$ leaves. Its stable set polytope is a pyramid over the
$m$-cube. It has $2m+1$ facets, but every simple extension has at
least $2^m+1$.

\begin{corollary}[Paths]\label{c:paths}
Let $D$ be an acyclic directed graph with nodes $s$ and $t$ such that there are at
least two $s$--$t$ paths. Let $s=v_0,v_1,\dots,v_k=t$ be the nodes that lie on
every $s$--$t$ path, in their order along the paths. For the convex hull of
the arc incidence vectors of the $s$--$t$ paths \eqref{e:product} holds, where the
numbers $n_C$ are the numbers of $v_{i-1}$--$v_i$ paths, $1\le i\le k$, that are at
least two.
\end{corollary}

\begin{proof}
An $s$--$t$ path is an arbitrary choice of a $v_{i-1}$--$v_i$ path for each
$i$. This gives a product, and unique paths contribute points. So we may
assume $k=1$. We may delete arcs and nodes that lie on no $s$--$t$ path. An arc
on every path would have its ends on every path, so it would lead from $s$ to
$t$ and be the only path. So every arc coordinate is binary. Let $G$ be the underlying
undirected multigraph.

First, $G-v$ is connected for every node $v$. Let $u\ne v$ be a node. It lies on
an $s$--$t$ path $Q$. The part of $Q$ before $u$ or the part after $u$
avoids $v$. So $u$ is connected in $G-v$ to $s$ or to $t$. If $v\in\{s,t\}$,
then $u$ is connected to the other one of $s$ and $t$. If $v\notin\{s,t\}$, then
some $s$--$t$ path avoids $v$, so $s$ and $t$ are connected in $G-v$. This proves
the claim.

The convex hull of the paths is the set of nonnegative flows of value one from
$s$ to $t$, since $D$ is acyclic. The average of all path vectors is positive on
every arc. So the affine hull is the set of all real flows of value one, and
every cycle of $G$ gives, with signs $\pm1$, a vector in its translation space.
At a node $v$ the flow equation is a relation among the coordinates of the arcs
at $v$, with coefficients $\pm1$. Let $(c_a)$ be another relation supported
on these arcs. Any two arcs $a,b$ at $v$ lie on a cycle of $G$ that contains no
further arc at $v$, because $G-v$ is connected. So $c_a=\pm c_b$. Hence the arcs at $v$
form a minimal dependence. These sets connect all arcs. Apply
Theorem~\ref{t:binary}, and in general Lemma~\ref{l:product}.
\end{proof}

For $k=1$ this is \cite[Theorem~6.1]{KW}.

\section{\texorpdfstring{$2$-level polytopes}{2-level polytopes}}

A polytope $P$ is \emph{$2$-level} if for each facet $F$ all vertices of $P$
outside $F$ lie on one hyperplane parallel to $F$. So for each facet $F$
there is a binary function $s_F$ that vanishes on $F$ and is $1$ at the other
vertices, and $P=\{x\in\aff P:s_F(x)\ge0\text{ for all }F\}$. For these
polytopes the map to a product of simplices is compatible with the projection
on all of $R$.

\begin{theorem}\label{t:two}
Let $P$ be a $2$-level polytope of positive dimension. Let $\cC$ be the set of
components of the family $(s_F)_F$. Then $P$ is affinely isomorphic to a product
$\prod_{C\in\cC}P_C$ of polytopes $P_C$ of positive dimension, where the facets
of $P_C$ are given by the $s_F$ with $F\in C$. No $P_C$ is a product
of two polytopes of positive dimension.

Let $\pi:R\to P$ be an extension that is simple over a spanning set. Then
there is an affine surjection $h$ such that $\pi$ is the composition
\[
           R\ \xrightarrow{\ h\ }\
           \prod_{C\in\cC}\Delta(\vertx P_C)\
                  \longrightarrow\ \prod_{C\in\cC}P_C=P ,
\]
where the second map is the product of the vertex simplex maps. In particular
\eqref{e:product} holds with $n_C=|\vertx P_C|$.
\end{theorem}

\begin{proof}
Let $W$ be the translation space of $\aff P$. Since $P$ is bounded, the
$\diff s_F$ span $W^*$. Let $U_C\subset W^*$ be the span of the $\diff s_F$ with
$F\in C$. Every relation is a sum of relations supported on minimal dependences,
and each of these lies in one component. So $W^*=\bigoplus_CU_C$. Let
$W=\bigoplus_CW_C$ be the dual decomposition. After choosing an origin in
$\aff P$, a function $s_F$ with $F\in C$ depends only on the component in
$W_C$. So $P=\prod_CP_C$ with $P_C=\{y\in W_C:s_F(y)\ge0\text{ for }F\in C\}$.
If some $P_C$ were a product of two polytopes of positive dimension, then the
linear parts of its facet slacks would lie in two complementary subspaces, and
both kinds would occur. Every relation would split accordingly, and no minimal
dependence could contain both kinds. This contradicts the definition of a
component.

Apply Lemma~\ref{l:weights} to the family $(s_F)_F$. Let $t_{Cj}>0$. By (b)
the vector $q_{Cj}$ equals $s_C(y)$ for a point $y\in\aff P$. Its entries are
nonnegative. So the component of $y$ in $W_C$ is a point $y_{Cj}\in P_C$. The
map $s_C$ is injective on $W_C$. So (a) and (c) give, for the component
$\pi_C:R\to P_C$ of $\pi$,
\[
           \pi_C=\sum_{j:\,t_{Cj}>0}t_{Cj}\,g_j\,y_{Cj}
           \qquad\text{on }R .
\]
Write each $y_{Cj}$ as a convex combination
$\sum_{v\in\vertx P_C}\mu_{Cj,v}\,v$, and put
$h_{C,v}=\sum_jt_{Cj}\,g_j\,\mu_{Cj,v}$. By (a) this defines an affine map
$h_C:R\to\Delta(\vertx P_C)$ whose composition with the vertex simplex map is
$\pi_C$. Let $h=(h_C)_C$. If $\pi(x)=(v_C)_C$ is a vertex of $P$, then
$h_C(x)=e_{v_C}$, because the vertex $v_C$ is a convex combination of vertices of
$P_C$ in only one way. So the image of $h$ contains all
vertices of the product, and $h$ is onto. The lower bounds in
\eqref{e:product} follow from the dimension of the product and
Lemma~\ref{l:product}(b). The product of the vertex simplices attains them.
\end{proof}

With $R=P$ we get a statement about $P$ alone.

\begin{corollary}\label{c:own}
If the vertices of a $2$-level polytope $P$ that lie on exactly $\dim P$ facets
affinely span $\aff P$, then $P$ is affinely isomorphic to a product of
simplices.
\end{corollary}

\begin{proof}
For $\pi=\mathrm{id}$ the first map in Theorem~\ref{t:two} is injective and onto.
\end{proof}

\begin{corollary}\label{c:graphlift}
Let $P$ be a $2$-level polytope of positive dimension. There is a simple
extension $\pi:R\to P$ that restricts to an isomorphism between the graphs of
$R$ and $P$ if and only if any two vertices of each factor $P_C$ in
Theorem~\ref{t:two} are adjacent. If there is such an extension and $P$ is
centrally symmetric, then $P$ is a parallelotope.
\end{corollary}

\begin{proof}
Let $\pi$ be such an extension, and take $h$ from Theorem~\ref{t:two}. It maps the
vertices of $R$ bijectively to the vertices of $\prod_C\Delta(\vertx P_C)$. The
preimage of an edge of the product is a face of $R$. It contains exactly two
vertices of $R$, so it is an edge. Hence two vertices of $P$ that differ in only
one factor are adjacent in $P$. So any two vertices of $P_C$ are
adjacent. Conversely, if this holds, then the product of the vertex simplices has
the required property.

If $P$ is centrally symmetric, so is each $P_C$. In dimension at least two,
opposite vertices are not adjacent, since the segment between them contains the
center. So every $P_C$ is a segment.
\end{proof}

\section{Central symmetry}

Let $P$ be a centrally symmetric polytope with center $0$ that spans its
ambient space. An \emph{equivariant} simple extension of $P$ is a simple
extension $\pi:R\to P$ with an affine map $\tau$ on $\aff R$ such that $\tau(R)=R$,
$\tau^2=\mathrm{id}$ and $\pi\tau=-\pi$. The midpoint of an interior point and
its image under $\tau$ is a fixed point of $\tau$ in the interior of $R$, and
$\pi$ maps it to $0$. We take it as the origin. Then $\pi$ and $\tau$ are
linear. Let $E^+$ and $E^-$ be the eigenspaces of $\tau$ for the eigenvalues
$1$ and $-1$. Note that $\pi=0$ on $E^+$.

\begin{theorem}\label{t:minus}
Let $P$ be a centrally symmetric $2$-level polytope of positive dimension. Let
$m_C$ be the number of pairs of opposite vertices of the factor $P_C$ in
Theorem~\ref{t:two}. Every equivariant simple extension of $P$ satisfies
\[
      \dim E^-\ge\sum_Cm_C,\qquad \dim E^+\ge\sum_C(m_C-1),
\]
and one such extension attains both bounds. There is an equivariant simple
extension with $\tau$ the identity on $\ker\pi$ if and only if $P$ is linearly
isomorphic to a product of crosspolytopes.
\end{theorem}

\begin{proof}
The factors $P_C$ are centrally symmetric. Let $Q=\prod_C\Delta(\vertx P_C)$, let
$\sigma:Q\to P$ be the product of the vertex simplex maps, and let $\rho$ be the
affine involution of $Q$ that exchanges the coordinates of opposite vertices in
each factor. Then $\sigma\rho=-\sigma$. Let $h:R\to Q$ be the map from
Theorem~\ref{t:two}, so $\sigma h=\pi$. Put $h'=\frac12(h+\rho h\tau)$. Then
\[
  \sigma h'=\tfrac12(\pi-\pi\tau)=\pi,\qquad h'\tau=\rho h' .
\]
Over a vertex of $P$ the map $\sigma$ has only one preimage, a vertex of $Q$. So
the image of $h'$ contains all vertices of $Q$, and $h'$ is onto. Its linear
part is a surjection onto the translation space of $Q$ that commutes with the
involutions. So it maps $E^-$ and $E^+$ onto the corresponding
eigenspaces of $\rho$. The translation space of $\Delta(\vertx P_C)$ consists of the vectors with
coordinate sum zero. There the eigenspaces for $-1$ and $1$ have dimensions $m_C$
and $m_C-1$. This proves the bounds, and $Q$ with $\rho$ attains them.

The kernel of $\pi$ is invariant under $\tau$ and contains $E^+$, and $\pi(E^-)$ is
the span of $P$. So $\tau$ is the identity on $\ker\pi$ if and only if $\pi$ is
injective on $E^-$, that is, if and only if $\dim E^-=\dim P$. One vertex from each opposite pair of $P_C$
together span the linear span of $P_C$, so $m_C\ge\dim P_C$. By the first
bound, $\dim E^-=\dim P$ forces $m_C=\dim P_C$ for all $C$. Then the chosen vertices
form a basis, and $P_C$ is a crosspolytope. Conversely, let $P$ be a product of
crosspolytopes. The product of their vertex simplices, with the involution that
exchanges opposite vertices in each factor, is an equivariant simple extension. As
above, its $(-1)$-eigenspace has one dimension for each pair of opposite vertices of a
crosspolytope, so its dimension is $\dim P$.
\end{proof}

Kalai conjectured that every centrally symmetric polytope of dimension $d$ has at
least $3^d$ nonempty faces, where the polytope itself is counted \cite{Kalai}. This
is known for simplicial polytopes by a theorem of Stanley \cite{St}. One might try to
reach other polytopes by writing them as sections of a simplicial polytope by the
$(-1)$-eigenspace of a symmetry. Among the $2$-level polytopes only some cases of
equality in the conjecture arise in this way. The \emph{free sum} of polytopes with
$0$ in their interiors is the convex hull of their union when they are placed in
complementary linear subspaces. It is polar to the product of the polars.

\begin{corollary}\label{c:section}
Let $P$ be a centrally symmetric $2$-level polytope of positive dimension $d$.
There are a simplicial polytope $S$ with $0$ in its interior and a linear
involution of $S$ with $(-1)$-eigenspace $E$ such that $P$ is linearly isomorphic to
$S\cap E$ if and only if $P$ is linearly isomorphic to a free sum of cubes. In this
case $P$ has exactly $3^d$ nonempty faces.
\end{corollary}

\begin{proof}
The polar of a simplicial polytope with $0$ in its interior is simple, and
the polar of $S\cap E$ is the image of the polar of $S$ under the projection whose
kernel is the annihilator of $E$. This annihilator is the $1$-eigenspace of the dual
involution. So $P$ is a section as described if and only if its polar $P^\circ$ has
an equivariant simple extension with $\tau$ the identity on $\ker\pi$. The
polar of a centrally symmetric $2$-level polytope is $2$-level, because the
pairing of the vertices of $P$ with those of $P^\circ$ takes only the values
$\pm1$. By Theorem~\ref{t:minus}, $P^\circ$ is a product of crosspolytopes. This
means that $P$ is a free sum of cubes. A segment has three nonempty
faces, the number of nonempty faces is multiplicative for products, and it does not change
under polarity. Free sums of cubes arise from segments by products and
polarity.
\end{proof}

It is essential that $E$ is the whole eigenspace. Every centrally symmetric polytope is a
linear image of the simplex on its vertices, and the projection is equivariant for the
permutation that exchanges opposite vertices. Dually, every centrally symmetric polytope is a
section of a simplex by a \emph{subspace} of the $(-1)$-eigenspace of an
involution.

\section*{Contributions and use of AI}

The mathematics in this paper was found and written by AI systems run by Mack
Grenfell. GPT-6.3 Astra, working in Codex, found the results and wrote the
first version. Claude Opus 5.6 checked the proofs again, rewrote the
text, stated Theorems~\ref{t:binary} and~\ref{t:two} for extensions that are simple over a
spanning set, added Remark~\ref{r:unbounded}, parts (b), (c) and (e) of Corollary~\ref{c:graph}
and Corollaries~\ref{c:paths} and~\ref{c:own}, and wrote the test programs. No person has
checked the proofs, the paper has not been peer reviewed, and there is no formal
verification.

The programs use exact arithmetic. One tests consequences of the theorems on all
$361$ classes of full-dimensional polytopes with vertices in $\{0,1\}^d$ for
$d=2,3,4$, up to symmetries of the cube, and on random extensions. The other checks
the hypotheses and the counts of Section~3 for all graphs and acyclic networks on five
nodes and for larger named examples. The programs, their output and the source of this
paper are at \url{https://github.com/macklpgr/simple-extensions}.


\begin{thebibliography}{99}\raggedright\small
\bibitem{KW} V.~Kaibel and M.~Walter.
Simple extensions of polytopes.
\emph{Mathematical Programming} \textbf{154} (2015), 381--406.
\dto{10.1007/s10107-015-0885-2}. Theorem numbers follow
\href{https://arxiv.org/abs/1311.3470v2}{arXiv:1311.3470v2}.

\bibitem{KWo} V.~Kaibel and M.~Wolff.
Simple 0/1-polytopes.
\emph{European Journal of Combinatorics} \textbf{21} (2000), 139--144.
\dto{10.1006/eujc.1999.0328}.

\bibitem{Kalai} G.~Kalai.
The number of faces of centrally-symmetric polytopes.
\emph{Graphs and Combinatorics} \textbf{5} (1989), 389--391.
\dto{10.1007/BF01788696}.

\bibitem{Ma} R.~K.~Martin.
Using separation algorithms to generate mixed integer model reformulations.
\emph{Operations Research Letters} \textbf{10} (1991), 119--128.
\dto{10.1016/0167-6377(91)90028-N}.

\bibitem{PP} N.~Pelleriti and S.~Pokutta.
A near-cubic lower bound on the extension complexity of the spanning
tree polytope. Preprint, 2026.
\href{https://arxiv.org/abs/2612.14834v2}{arXiv:2612.14834v2}.

\bibitem{St} R.~P.~Stanley.
On the number of faces of centrally-symmetric simplicial polytopes.
\emph{Graphs and Combinatorics} \textbf{3} (1987), 55--66.
\dto{10.1007/BF01788529}.

\bibitem{TWZ} H.~R.~Tiwary, S.~Weltge and R.~Zenklusen.
Extension complexities of Cartesian products involving a pyramid.
\emph{Information Processing Letters} \textbf{128} (2017), 11--13.
\dto{10.1016/j.ipl.2017.07.011}.

\bibitem{W} M.~Walter.
\emph{Investigating polyhedra by oracles and analyzing simple extensions of
polytopes}. Dissertation, Otto-von-Guericke-Universit\"at Magdeburg, 2016.
\dto{10.25673/4390}.
\end{thebibliography}
\end{document}